\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Realizing Horn rules by polynomial equations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Realizing Horn Rules by Polynomial Equations},
  pdfkeywords={Horn rules, auxiliary predicates, finite fields, algebraic complexity, existential theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\R}{\mathbb R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\Eq}{\mathsf{EQ}}
\newcommand{\Bad}{\mathsf{NonReal}}
\newcommand{\Good}{\mathsf{Real}}
\newcommand{\classP}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\ER}{\exists\mathbb R}
\newcommand{\cl}{\operatorname{cl}}
\allowdisplaybreaks[2]
\begin{document}
\title{Realizing Horn Rules by Polynomial Equations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A list of Horn rules prescribes linear tests on $K^d$ but leaves the meanings of its auxiliary predicates open. We ask whether systems of polynomial equations of degree at most $D$ can define the auxiliaries on the same space and make every rule sound. Over each fixed finite field, this problem is $\classP$-complete for $D=1$ and $\coNP$-complete for every fixed $D\ge2$.

For each fixed $D\ge2$ we transform an integer polynomial system into a single rule list independent of the field. Its least feasible degree is $D$ over fields where the system has no solution and $D+1$ over fields where it has a solution. The visible tests are edge equalities on a graph of treewidth $D+3$. Forward chaining with at most two premises per rule gives exactly the visible implications. For one fixed set of input edges, every auxiliary predicate is needed to derive the same missing edge. Yet the same visible implications admit a different binary presentation using only linear equations. Conversely, we encode a certificate of nonrealizability by a polynomial-size system of quadratic equations for fixed $D$.
\end{abstract}


\section{What can the intermediate predicates mean?}\label{sec:intro}

Let $A,B,C$ denote $x=0$, $y=0$, $x=y$ on a plane over a field $K$.
Any two imply the third. Keep these three rules and introduce one auxiliary predicate $Z$ with rules
\[
                 A\to Z,\qquad B\to Z,\qquad Z,C\to A .
\]
These rules work with $Z$ defined by $xy=0$. No system of affine linear equations works. Its common zero set would have to contain both axes, hence the whole plane, yet $(1,1)$ satisfies $C$ and violates $A$.
Deleting the three new rules leaves exactly the same implications among $A,B,C$. Thus even in this example the cost of interpreting a proof depends on how the proof was written.

\subsection{The decision problem}

All fields are commutative. An instance $\cR$ consists of a dimension $d$, finite disjoint lists $\cV$ and $\cA$ of visible and auxiliary names, a homogeneous linear form $\ell_v$ for each $v\in\cV$, and rules
$B\to h$ with $B\subseteq\cV\cup\cA$ and $h\in\cV\cup\cA$.
Write $a=|\cA|$. The body $B$ is a conjunction, possibly empty. A rule is binary if $|B|\le2$. Several rules with the same head give alternative sufficient conditions.

On the message space $K^d$ put $X_v=\ker\ell_v$. A degree-$D$ interpretation assigns to each $z\in\cA$ a set $X_z$ of common zeros of finitely many polynomials in $K[x_1,\ldots,x_d]$, each of total degree at most $D$. Constants and the empty system are allowed. There are no extra quantified coordinates. A single assignment must satisfy all the inclusions
\begin{equation}\label{eq:sound}
                \bigcap_{u\in B} X_u\ \subseteq\ X_h
                         \qquad (B\to h\text{ in }\cR),
\end{equation}
where the empty intersection is $K^d$. Let $\delta_K(\cR)$ be the least \emph{positive} such $D$, with value $\infty$ if there is none.
Write $\Good_D(K)$ for the problem $\delta_K(\cR)\le D$ and $\Bad_D(K)$ for its complement.

Independently, start from $S\subseteq\cV$ and append heads of rules whose bodies are present until no new name appears. Write $\cl_{\cR}(S)$ for the resulting set. We call $\cR$ \emph{conservative} over $K$ if for every $S$
\begin{equation}\label{eq:conserve}
 \cl_{\cR}(S)\cap\cV
   =\left\{ v\in\cV:\ \bigcap_{u\in S} X_u\subseteq X_v\right\}.
\end{equation}
Any sound interpretation gives the inclusion from left to right by induction. Conservativity is a property of the instances used in our lower bounds. The decision problem asks only for \eqref{eq:sound}.

\subsection{Results and input conventions}

Write $\Eq(K)$ for solvability over $K$ of a finite system of polynomial equations over $\Z$. Use arithmetic circuits with binary $+,-,\times$ gates, binary integer constants, shared subcircuits and output tests for zero. Forms in a computational input have binary integer coefficients, interpreted through $\Z\to K$. The dimension, coordinates, names, rules and all occurrences in their bodies are explicit. In particular $d$ is at most the input length. We count variables, gates, wires, tests and constant bits in the circuit size $n\ge1$, taking size one for an empty system. The subscript in $O_D$ allows constants depending only on $D$.

\begin{theorem}[Uniform degree jump]\label{thm:jump}
Fix $D\ge2$. From a system $Y$ of size $n$ one can construct, in polynomial time and independently of the field, binary rules $\cR$ with
\begin{equation}\label{eq:jump}
   \delta_K(\cR)=
      \begin{cases}
       D,&Y(K)=\varnothing,\\
       D+1,&Y(K)\ne\varnothing
      \end{cases}
      \qquad\text{for every field }K .
\end{equation}
Here $Y(K)$ is the set of simultaneous solutions. The construction has the following properties.
\begin{enumerate}
\item The visible tests are edge equalities on a graph of treewidth exactly $D+3$, with one vertex fixed to zero. The rules are conservative over every field.
\item There are $O_D(n)$ graph vertices, names and rules. The directed graph with an arc $u\to z$ for each auxiliary premise $u$ of a rule with auxiliary head $z$ is acyclic of depth $O_D(\log(n+2))$.
\item For a fixed set $S$ of visible edges, there is a target $e_*\in\cl_{\cR}(S)\setminus S$. After deleting any one auxiliary and all rules mentioning it, $e_*$ can no longer be derived from $S$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complexity]\label{thm:complexity}
For fixed $D\ge2$, $\Bad_D(K)$ and $\Eq(K)$ are polynomial-time many-one equivalent by the same maps for all fields $K$. In particular $\Bad_D(\R)$ is $\ER$-complete. For each fixed finite field $K$ the classifications are
\[
\begin{array}{c|cc}
 & \Good_D(K) & \Bad_D(K)\\ \hline
 D=1 & \classP\text{-complete} & \classP\text{-complete}\\
 D\ge2\text{ fixed} & \coNP\text{-complete} & \NP\text{-complete}.
\end{array}
\]
We use logarithmic-space many-one reductions for the first row and polynomial-time many-one reductions for the second. Hardness holds already on conservative binary instances.
\end{theorem}

The depth bound measures only dependencies among auxiliaries. The deletion condition concerns a fixed rule list. Proposition~\ref{prop:redesign} determines the exact minimum number of auxiliary names if one is free to replace that list while keeping binary rules and the same visible implications.

\Needspace{8\baselineskip}
\subsection{Relation to earlier work}

There are two separate issues in interpreting a proof. The first is how to compute the least sets allowed at the intermediate steps. The second is which arithmetic properties a prescribed proof can express.

\paragraph{Least sets and their certificates.}
The least-model principle used here is a special case of the abstract Horn fixed-point theorem of Hetzl and Kloibhofer \cite[Theorem 32]{HK}. Here the abstraction sends a set of points to its degree closure, and concretization is inclusion of the closed sets into the power set. Nie and Wang \cite{NW} study this closure over finite fields. Related work on polynomial invariants \cite{MOS,Sharma} and Horn verification \cite{KG,Fedy} uses restricted languages for predicates. In particular, the rank increase obtained from a new evaluation vector also occurs in \cite[Theorem 3 and Section 4.3]{Sharma}. Our rules evaluate every premise and conclusion at the same point.

For this particular model, Li \cite[Theorem 6.1 and Propositions 6.2--6.3]{LiHorn} gives the least interpretation, a certificate with at most $a\binom{d+D}{D}$ insertions and a linear rank test. We include the arguments to make the reductions explicit. Section~\ref{sec:cert} encodes all rule choices in one polynomial-size quadratic system. Section~\ref{sec:linear} proves hardness for the linear test itself.

\paragraph{Encoding arithmetic.}
Constructions of von Staudt type encode arithmetic by incidence constraints in matroid representation problems \cite{KPY}. Dougherty, Freiling and Zeger \cite{DFZ} give an equivalence over fields between polynomial solvability and scalar-linear network coding. In the present setting, Example 6.4 of \cite{LiHorn} uses multiplication in odd characteristic to detect a particular arithmetic condition.

Theorem~\ref{thm:jump} encodes an arbitrary system in the minimum degree of a prescribed proof. Solvability forces \emph{failure} at the specified degree. The visible implications remain the same over every field. Sections~\ref{sec:gates}--\ref{sec:proof} prove this while making every auxiliary necessary for one visible conclusion. Section~\ref{sec:consequences} gives the complexity and logical consequences.

\section{Short certificates of nonrealizability}\label{sec:cert}

For $D\ge0$ let $\nu_D(x)$ list the values at $x$ of all monomials of total degree at most $D$, including $1$, and put $H=\binom{d+D}{D}$. For $T\subseteq K^d$ define
\[
  L(T)=\spn_K\{\nu_D(x):x\in T\},\qquad
  \cC_D(T)=\{x:\nu_D(x)\in L(T)\}.
\]
Linear dependence between monomial functions on $K^d$ causes no difficulty. A polynomial of the given degree is a linear functional evaluated on $\nu_D(x)$. A basis of the annihilator of $L(T)$ thus defines $\cC_D(T)$ by equations. Conversely, every such equation vanishing on $T$ vanishes on $\cC_D(T)$. In particular this is the least allowed set containing $T$, and $L(\cC_D(T))=L(T)$.

\begin{lemma}[Least interpretation, cf.\ {\cite[Theorem 6.1]{LiHorn}}]\label{lem:least}
Start all auxiliary sets at $\varnothing$ and update them simultaneously, leaving the visible sets unchanged, by
\begin{equation}\label{eq:update}
 X_z\ \longleftarrow\
 \cC_D\left(X_z\ \cup\
       \bigcup_{B\to z}\ \bigcap_{u\in B} X_u\right).
\end{equation}
After at most $aH$ strict rounds one obtains the least interpretation satisfying the auxiliary-headed rules. The instance is realizable exactly if this interpretation passes all visible-headed rules.
\end{lemma}
\begin{proof}
The empty set at initialization is defined by $1=0$. Every strict enlargement of a closed set raises its span dimension. The sum of these dimensions is at most $aH$. At stabilization the auxiliary-headed rules hold, and monotonicity keeps the iteration inside every interpretation satisfying those rules. A visible-headed violation persists when any auxiliary sets are enlarged.
\end{proof}

The point lists of \cite[Proposition 6.2]{LiHorn} avoid recursively unfolding a violation. To obtain a uniform polynomial reduction when the rule list is part of the input, we also encode the choices of rules within one system of equations.

\begin{proposition}[A list of point insertions]\label{prop:short}
Nonrealizability at degree $D$ has a certificate using at most $aH$ inserted points and one final point. For the integer inputs of Section~\ref{sec:intro} and fixed $D$ one can produce in polynomial time a system of integer polynomial equations of degree at most two that has a solution over $K$ exactly when such a certificate exists.
\end{proposition}
\begin{proof}
Keep an initially empty list at each auxiliary. An insertion chooses a rule $B\to z$ with auxiliary head and a point $x$. For every visible premise $v$ check $\ell_v(x)=0$. For every auxiliary premise $u$ supply coefficients expressing $\nu_D(x)$ as a linear combination of vectors already on the list at $u$. Append $\nu_D(x)$ at $z$. At the final point perform the same premise checks for a rule with visible head $v$ and require $\ell_v(x)\ne0$.

In a sound interpretation every insertion at $z$ is a point of $X_z$, by induction and closedness. Thus the last step contradicts soundness. Conversely, make any available insertion that increases the rank at its head until none is available. There are at most $aH$ such steps. At each auxiliary take the inverse image under $\nu_D$ of the span of its list. These sets are closed. If an auxiliary-headed rule failed, its violating point would permit another rank increase. So in a nonrealizable instance there must now be a visible-headed failure. This is an existence argument and does not assume an efficient way to find the next insertion.

We give the encoding explicitly. Put $N=aH+1$. Each slot $i$ has a point $x_i$. In the first $N-1$ slots choose one auxiliary-headed rule or an idle symbol. In slot $N$ choose one visible-headed rule. If there is no visible-headed rule, output $1=0$. For a list of $r$ choices in a slot use selector bits $e_1,\ldots,e_r$, with $e_j(e_j-1)=0$. Impose
\[
 s_0=0,\qquad s_j=s_{j-1}+e_j,\qquad s_{j-1}e_j=0
 \quad(1\le j\le r),\qquad s_r=1 .
\]
After the first selection the running sum is one and no further selection is possible. This avoids cancellation in positive characteristic.

Let $b_{iu}$ be the sum of the selectors at $i$ whose rule has $u$ in its body, and $h_{iu}$ the sum for rules with head $u$. The idle symbol contributes to neither. These sums are bits. Impose $b_{iv}\ell_v(x_i)=0$ for every visible $v$. Write $M_i=\nu_D(x_i)$. For every auxiliary $u$ impose
\begin{equation}\label{eq:cert}
 b_{iu}M_i=\sum_{j<i}\lambda_{iuj}M_j,\qquad
 (1-h_{ju})\lambda_{iuj}=0\quad(j<i).
\end{equation}
The second equation prevents borrowing a vector from a different head or an idle slot. With $b_{iu}=0$ one may take all the coefficients to be zero. Finally require
\[
          z\sum_{v\in\cV} h_{Nv}\ell_v(x_N)=1 .
\]
A certificate gives a solution by padding with idle slots before its final step. Conversely, deleting idle slots from a solution gives exactly the insertion checks and a violated conclusion.

If $L$ is the explicit input length, the selectors, sums and linear tests cost $O(NL)$ arithmetic gates. Computing the $M_i$ costs $O_D(NH)$, and \eqref{eq:cert} costs $O(N^2aH)$ since its first equality has $H$ coordinates. Introducing a variable and a defining equation for each arithmetic gate gives only linear and quadratic equations. Gate indices require at most logarithmically many bits in the circuit size. These extra variables belong only to the certificate. The message space remains $K^d$.
\end{proof}

Nonrealizability persists upon extending the field. The same points and the same coefficients still certify it. No assertion that the least sets themselves commute with extension is needed.

\Needspace{5\baselineskip}
For the Boolean tests in Section~\ref{sec:consequences}, encode $f=0$ by
\begin{equation}\label{eq:bit}
             e(e-1)=0,\qquad ef=0,\qquad fz=1-e .
\end{equation}
Then $e=1$ exactly when $f=0$. Use products for AND and $1-e$ for NOT, and set the output bit to one.

\section{Degree one}\label{sec:linear}

\subsection{A rank test and a lower bound}

At degree one the closed sets are affine subspaces and the empty set. In \eqref{eq:update} all nonempty sets obtained are linear subspaces. Indeed an intersection is empty or linear, and the affine hull of a nonempty union of linear spaces is their linear span. Replacing all empty auxiliary sets at the end by $\{0\}$ preserves soundness whenever the least interpretation is sound. A newly enabled body can then hold only at zero, which satisfies every head.

Consequently we can start at $\{0\}$ and work in the dual as in \cite[Proposition 6.3]{LiHorn}. Take $U_v=K\ell_v$ and initialize $U_z=(K^d)^*$ for each auxiliary. Update simultaneously by
\begin{equation}\label{eq:rank}
           U_z\ \longleftarrow\
           U_z\cap\bigcap_{B\to z}\left(\sum_{u\in B} U_u\right).
\end{equation}
An empty sum is zero and an empty intersection of subspaces is the full dual. These are the annihilators of the primal updates, since the annihilator of an intersection of finitely many subspaces is the sum of the annihilators. At stabilization check $\ell_v\in\sum_{u\in B}U_u$ for each $B\to v$ with visible head. There are at most $ad$ strict rounds. Gaussian elimination gives polynomial time over a fixed finite field. Sums, intersections and membership of the original forms commute with scalar extension, so the answer at degree one is unchanged by extension.

\begin{proposition}\label{prop:pc}
On each fixed finite field both degree-one problems are $\classP$-complete under logarithmic-space many-one reductions. Hardness holds with the three visible forms of Section~\ref{sec:intro} and conservative binary rules.
\end{proposition}
\begin{proof}
Use the monotone circuit value problem with fan-in two and a prescribed Boolean input \cite{Gold}. For each input or gate $i$ introduce an auxiliary $Z_i$. Keep the three implications on $A,B,C$ from the introduction. For each input add $A\to Z_i$ and, if its value is one, also $B\to Z_i$. For a disjunction add one rule from each operand to its gate. For a conjunction add a single rule with both operands. If $o$ is the output, finish with $Z_o,C\to A$.

In topological order the least degree-one sets are $A$ for value zero and the plane for value one, identifying a visible predicate with its truth set. The two initial possibilities follow from the affine hull of the axes. Union followed by affine hull and ordinary intersection act as disjunction and conjunction on this two-element chain. Thus a true output gives precisely nonrealizability, witnessed at $(1,1)$.

For either output the rules have a degree-two interpretation. Assign $A$ at zero and $A\cup B$ at one. The intersection of $C$ with $A\cup B$ is the origin. Hence the last rule is sound. The visible triangle already gives all visible consequences, proving conservativity. The list can be output by a logarithmic-space scan of the circuit. This proves hardness for $\Bad_1(K)$, and closure of $\classP$ under complement gives hardness for $\Good_1(K)$ as well.
\end{proof}

\subsection{The ranks of visible subsets do not suffice}

\begin{example}\label{ex:rank}
Over $\QQ$ or $\F_{13}$ consider the six rows below as forms on $(X,Y,Z)$, with $b\in\{4,5\}$.
\[
 (1,0,1),\quad(2,0,1),\quad(0,1,1),\quad(0,2,1),
 \quad(3,3,1),\quad(4,b,1).
\]
The distinct absolute values of the twenty integer three-row determinants are
\[
\begin{array}{c|l}
 b=4& 1,2,3,4,5,7,8,10,12\\
 b=5& 1,2,3,4,5,7,8,11,12,14 .
\end{array}
\]
No determinant is zero or divisible by $13$, so both row lists have the same rank on every subset. Include every implication from a visible triple to a remaining visible name, and add
\[
       1,2\to L,\qquad 3,4\to L,\qquad L,5\to6 .
\]
The least linear set at $L$ is the plane $Z=0$ spanned by the two coordinate axes in that plane. On its intersection with test $5$ we have $X+Y=0$. Test $6$ holds throughout this line for $b=4$ and fails at $(1,-1,0)$ for $b=5$. The two equations $Z=0$ and $XY=0$ work at $L$ in both cases, since the union of the axes meets test $5$ only at zero. This also proves conservativity because the triple rules give every visible implication. The visible ranks agree on every subset, yet the minimum degrees are one and two. The intermediate subspaces in \eqref{eq:rank} retain information that the visible rank function forgets.
\end{example}

\section{Forcing an arithmetic operation}\label{sec:gates}

Suppose an auxiliary head must contain several given subspaces. Its least possible truth set at degree $D$ is the degree closure of their union. The two rows below turn this observation into arithmetic. Each group in a column headed by $1$, $2$ or $3$ is one alternative body. Commas within a group mean conjunction. Coordinates not mentioned are free.
\begin{equation}\label{eq:gates}
\begin{array}{lccc}
\toprule
 \text{equation for the head} &1&2&3\\
\midrule
 t(x+y-z)=0 &t=0& x=z,\ y=0& y=z,\ x=0\\
 xy-zt=0 &x=0,\ z=0& y=0,\ t=0& x=t,\ y=z\\
\bottomrule
\end{array}
\end{equation}

In four coordinates the multiplication row has a classical geometric interpretation. The projectivizations of its three planes are mutually skew lines on the quadric $xy=zt$, as in the regulus construction in \cite[Theorem 8.26]{Casse}. We need an affine statement about all polynomial functions of bounded degree, including on the two-element field.

\begin{lemma}\label{lem:arith}
Take $x,y,z,t$ to be distinct coordinate slots. For each row of \eqref{eq:gates} the degree-two closure of the three subspaces together is the indicated zero set. The degree-one closure is the whole space.
\end{lemma}
\begin{proof}
Over an infinite field polynomial functions determine their coefficients. Over $\F_q$ reduce by $X^q=X$ in each variable. This never increases total degree. A polynomial of individual degrees less than $q$ vanishing everywhere is zero, by the univariate root bound and induction on the number of variables. We can therefore reason coefficientwise after setting coordinates to zero.

In the first row a polynomial of degree at most two vanishing on $t=0$ has only terms containing $t$. Taking $x=y=z=0$ and leaving all other coordinates free removes every term except $tx,ty,tz$. The last two subspaces make their coefficients proportional to $(1,1,-1)$.

In the second row each remaining term must involve a member of $\{x,z\}$ and one of $\{y,t\}$. The possibilities $xy,xt,zy,zt$ restrict on the last subspace to $xy,x^2,y^2,xy$. The first three distinct functions are linearly independent even over $\F_2$, by evaluation at $(1,0),(0,1),(1,1)$. Only multiples of $xy-zt$ survive. In both rows the displayed polynomial does vanish on the union, and no nonzero affine function survives.
\end{proof}

For example over $\F_5$ in four coordinates the multiplication row starts with $73$ points. The three planes have $25$ points each and meet pairwise only at zero. It forces $145$ points, since for nonzero $(x,z)$ there are five choices of $(y,t)$ satisfying $xy=zt$, and for $(x,z)=(0,0)$ there are $25$.

\begin{lemma}[Changing the degree]\label{lem:pad}
For $k\ge1$ the union of $k$ distinct coordinate hyperplanes has full degree-$(k-1)$ closure and is closed at degree $k$. For $D\ge2$ let $s=D-2$, take fresh slots $w_1,\ldots,w_s$ and write $W=\prod_{j=1}^s w_j$, with empty product one. Add each $w_j=0$ as an alternative body to a row with polynomial $f$ in \eqref{eq:gates}. Its degree-$D$ closure is $Wf=0$, and its degree-$(D-1)$ closure is the whole space.
\end{lemma}
\begin{proof}
In a reduced representative, vanishing on a coordinate hyperplane makes every term contain that coordinate. This proves the first assertion using the product of all $k$ coordinates. For the second, every surviving term is divisible by $W$. After division, specialize the $w_j$ at any nonzero values. The resulting polynomial vanishes on the original three subspaces and has degree at most two, or at most one for the lower budget. Apply Lemma~\ref{lem:arith}. The slices with $W=0$ are included from the start. The polynomial $Wf$ itself attains the stated closure at degree $D$.
\end{proof}

\subsection{Circuit coordinates and wire tests}\label{sec:normalize}

Use a distinguished coordinate $t$ for the unit. On $t\ne0$ a coordinate $x$ represents $x/t$. The first row of \eqref{eq:gates} now asserts addition and the second multiplication. We convert $Y$ into a list of these operations and a list of \emph{wire tests}, each an equality between coordinates or an equality to zero. The lists have the following properties.
\begin{enumerate}
\item With $t\ne0$, satisfying all the operations and tests gives a solution of $Y$ after division by $t$. Every solution lifts with $t=1$.
\item With the operations ignored, the wire tests alone have a common solution with $t=1$.
\end{enumerate}

For detail, give each circuit input and gate value a slot. Use fresh local input and output slots at each occurrence of an operation, and wire equalities to connect them to the corresponding values. Thus repeated operands do not identify the independent slots in Lemma~\ref{lem:arith}. Build nonnegative constants from $0$ and $t$ by doubling and addition along the binary expansion. Represent the negative of a value by a new slot whose sum with the original value must be zero. Subtraction is then addition of a negative. Test an output for zero by adding a fresh zero to it and requiring the fresh sum to be zero. For both kinds of zero requirement the tested sum is used nowhere else. Only the base constants zero and one are fixed by wire tests to $0$ and $t$, respectively.

With operations enforced, the two identities on normalized values prove the first property. When operations are ignored, the equality classes of the unit and zero are disjoint, since no zero test identifies the value being tested with its fresh sum. Set the unit class to one and the other classes to zero. This proves the second property, even for a contradictory constant equation. Shared gates are retained and the total number of slots and tests is $O(n)$. Tautological wire tests may be dropped.

\section{A sparse system of binary rules}\label{sec:graph}

We now construct the instance in Theorem~\ref{thm:jump}. There are two requirements on the same rules. At a point with $t\ne0$ they must test the arithmetic operations. Starting with a particular list of visible equalities they must also give a derivation using every auxiliary. We use a cycle for the derivation and extra vertices to supply equalities to the arithmetic rules.

\Needspace{12\baselineskip}
The following guide lists the intended meanings in the degree-$D$ construction. Lower bounds will require only that certain points belong to these sets in \emph{every} candidate interpretation.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Name & Intended condition\\
\midrule
$T,\ R_i$ & All path edges, or all except the $i$th, respectively\\
$E_{pq}$ & Two path vertices have the same value\\
$O$ & One operation equation holds or $W=0$\\
$B_0$ & $T$, all $R_i$ and all equality names hold\\
$G$ & All of $K^d$ at degree $D$, a union of hyperplanes at $D+1$\\
$F$ & $G$, operations, wire tests and the final equalities all hold\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Visible graph}

Place the circuit coordinates other than $t$, the $s$ coordinates $w_j$ and $D+1$ new coordinates $d_1,\ldots,d_{D+1}$ in any order on the interior of a path
\[
               c_0=0,\ c_1,\ \ldots,\ c_{m-1},\ c_m=t .
\]
The vertex $0$ has fixed value zero. Add the closing edge $e_*=\{0,t\}$, and write $e_i=\{c_{i-1},c_i\}$ for the path edges. In particular $m\ge4$. Add $D+1$ more vertices $h_1,\ldots,h_{D+1}$, called hubs. Join each hub to every path vertex and join all pairs of hubs. There are no other edges. Each vertex other than $0$ is a separate coordinate of the message space, including each hub.

For every edge $\{p,q\}$ put a visible name $[p=q]$ with its indicated meaning. We also use the edge itself to denote this name. Add all three implications from two edges of a triangle to the third. All remaining rules are specified below.

For any set of input edges the semantically implied visible edges are precisely the edges whose endpoints are connected by the input. Indeed equality propagates along paths. Distinct components can be separated by zero and one, assigning zero to the component of $0$. This argument works in every field.

\subsection{Conjunctions along the path}\label{sec:trees}

A conjunction tree on a nonempty list uses a balanced binary tree. Each internal node is a fresh name with one rule from its two children. A singleton list uses its leaf. Such nodes may always be interpreted by intersection, using the combined lists of defining equations without increasing degree.

Build a conjunction tree on $e_1,\ldots,e_m$ with root $T$. For each nonroot node make a new name for the conjunction of the leaves \emph{outside} its subtree. For a child of the root use a unary rule from the sibling's tree label. For every lower child use a binary rule from the parent's outside name and the sibling's tree label. Denote the outside names at the leaves by $R_i$. In the intersection interpretation $T$ asserts all path edges and $R_i$ all path edges other than $e_i$. Include the visible-headed rules
\begin{equation}\label{eq:short}
                      R_i,e_*\ \to\ e_i \qquad(1\le i\le m).
\end{equation}
This constructs all the $R_i$ with a linear number of names. In particular, if every path edge other than $e_i$ is present, $R_i$ is derivable without $e_i$.

\subsection{Equality tests supplied by the hubs}

Collect the distinct unordered pairs $\{p,q\}$ needed for the tests in the following list, omitting tautologies.
\begin{itemize}
\item All tests in the three bodies of each operation row in \eqref{eq:gates}, and $w_j=0$ for the extra bodies when used.
\item All wire tests, together with $w_j=t$ and $d_i=t$ for every applicable index.
\end{itemize}
Both endpoints of each pair are path vertices. Even for a pair already joined by a visible edge, introduce a fresh auxiliary $E_{pq}$ with rules
\begin{equation}\label{eq:proxy}
            T\to E_{pq},\qquad
        [p=h_k],[q=h_k]\to E_{pq}\qquad(1\le k\le D+1).
\end{equation}
Subscripts $pq$ and $qp$ refer to the same name. These rules can be interpreted by $p=q$, because $T$ makes all path values zero in the intersection interpretation.

For each operation take a fresh auxiliary $O$ with the three rules in its row of \eqref{eq:gates}, using the corresponding names $E_{pq}$ as premises. Add $E_{w_j0}\to O$ for each $j$. For instance a multiplication has bodies
\[
         \{E_{x0},E_{z0}\},\qquad
         \{E_{y0},E_{t0}\},\qquad
         \{E_{xt},E_{yz}\},
\]
as well as the extra singleton bodies.

\subsection{The last two conjunctions}

Build a conjunction tree with root $B_0$ on $T$, every $R_i$ and every $E_{pq}$. Make a new auxiliary $G$ and give it exactly the rules
\begin{equation}\label{eq:guard}
   B_0\to G,\qquad [0=h_k],[d_i=h_k]\to G
                        \quad(1\le i,k\le D+1).
\end{equation}
The second kind of rule uses visible edges directly. In particular, even if many equality names have been derived from $T$, these names cannot replace the two visible edges in \eqref{eq:guard}.

Finally build a conjunction tree with root $F$ on the following leaves, using each distinct leaf once.
\[
    G,\quad \text{all operation heads},\quad
    \text{the wire-test names }E_{pq},\quad
    E_{w_jt}\ (1\le j\le s),\quad E_{d_it}\ (1\le i\le D+1).
\]
Add $F\to e_*$. This completes the rule list.

\begin{lemma}\label{lem:hubs}
At degree at most $D$, every interpretation satisfying the auxiliary-headed rules has
\[
                 X_{E_{pq}}\supseteq\{p=q\},\qquad X_G=K^d .
\]
\end{lemma}
\begin{proof}
Fix all path values with $p=q=b$. Each defining equation at $E_{pq}$, viewed as a polynomial in the independent hub coordinates, vanishes on each of the $D+1$ hyperplanes $h_k=b$ by \eqref{eq:proxy}. Translate the hub variables by $b$ and apply Lemma~\ref{lem:pad}. The polynomial vanishes as a function on the entire slice.

Likewise, fix the path values with $d_i=0$ for one $i$. The direct visible rules of \eqref{eq:guard} force the entire hub slice at $G$. Varying the path values shows that $G$ contains each hyperplane $d_i=0$ in the full space. A second application of Lemma~\ref{lem:pad}, now to the $D+1$ distinct dummy coordinates, gives the assertion.
\end{proof}

The two uses of the degree bound play different roles. The hub variables allow equality tests without edges across the cycle. The $d_i$ allow $G$ to change from a compulsory full set at degree $D$ to a proper set at degree $D+1$.

\section{Proof of the uniform degree jump}\label{sec:proof}

\subsection{The three degree bounds}

\begin{proof}[Proof of \eqref{eq:jump}]
First suppose $Y(K)$ has a solution. Lift it with $t=1$, put $w_j=d_i=1$ for all indices and choose the hub values arbitrarily. At degree $D$ all required wire equalities and final equalities hold at their auxiliary names by Lemma~\ref{lem:hubs}. The same lemma implies that the generating subspaces of each operation really are contained in its truth set, whether or not the equality names have been assigned their smallest possible sets. Lemma~\ref{lem:pad} therefore forces the operation to hold at our point. Also $G$ holds everywhere. The conjunction rules force $F$, contradicting $F\to e_*$ since $t=1$.

At degree $D-1$ the operation heads are forced everywhere by the same argument and the lower-degree assertion of Lemma~\ref{lem:pad}. Choose a solution of just the wire tests with $t=1$ as in Section~\ref{sec:normalize}, and set all $w_j,d_i$ equal to one. Again $F$ is forced and $e_*$ fails. This excludes every positive degree below $D$, regardless of $Y(K)$.

For the upper bounds interpret all conjunctions by intersection and the unary copies by equality of sets. Interpret each $E_{pq}$ by $p=q$ and each operation head by $Wf=0$ for its displayed polynomial $f$. All their generating rules are sound. So are the triangle rules and \eqref{eq:short}, the latter because the cycle with one edge missing connects the endpoints of that edge.

If $Y(K)=\varnothing$, take $G$ to be the whole space. At a point of $F$ with $t\ne0$, all $w_j=t$, so $W\ne0$. The operation equations and wire tests would give a solution of $Y$ after division by $t$. Thus $F\to e_*$ holds, proving feasibility at degree $D$.

For arbitrary $Y$ one may instead take
\[
                       X_G=\{d_1d_2\cdots d_{D+1}=0\}.
\]
The direct rules in \eqref{eq:guard} make one of these factors zero. The rule from $B_0$ is also sound because $B_0$ includes $T$. At $F$ all $d_i=t$, which now forces $t=0$. This gives a degree-$(D+1)$ interpretation over every field.
\end{proof}

\subsection{Visible consequences and deletion of a name}

\begin{proof}[Proof of the structural assertions of Theorem~\ref{thm:jump}]
The last interpretation ensures that forward chaining gives no extra visible conclusions. Conversely, consider a connected component of a visible input. If it contains a hub $h$, follow input paths from $h$. The triangle rules derive the edge from $h$ to each vertex in that component, by induction along a simple path. They then give every existing edge within the component. Without a hub the component lies on the cycle. A missing edge with connected endpoints requires the entire complementary path. For a missing $e_i$, the outside construction derives $R_i$, and \eqref{eq:short} applies. For a missing $e_*$ every $e_i$ is given. The rules derive $T$, all outside names and all $E_{pq}$, hence $B_0$, $G$, every operation head and $F$. This proves \eqref{eq:conserve}.

Take $S=\{e_1,\ldots,e_m\}$ and target $e_*$. No visible hub edge can be the first such edge derived, since only triangles can produce one and each such body already needs a hub edge. Every triangle contains a hub. Hence the first derivation of $e_*$ must use $F$. The last tree needs every internal node, every operation head and $G$. The only available rule for $G$ is then the rule from $B_0$. Its tree needs all its internal nodes, all equality names, $T$ and all $R_i$. Producing $T$ uses every internal upward node of the path tree, and producing all $R_i$ uses every outside node. This accounts for every auxiliary. Removing any one of them and its incident rules prevents a first derivation of $e_*$.

For the width bound use the path of bags
\[
                 \{c_0,c_i,c_{i+1}\}\cup\{h_1,\ldots,h_{D+1}\},
                       \qquad 1\le i<m .
\]
Every edge is covered and each vertex occurs on an interval. This gives width at most $D+3$. Conversely the visible graph has minimum degree $D+3$. In a tree decomposition with the fewest bags among those of minimum width, any leaf bag has a vertex missing from its neighbor, or the bag could be dropped. Such a vertex occurs only in that bag, together with all its neighbors. The one-bag case is immediate. Hence the width is at least $D+3$.

Every triangle consists of three hubs, two hubs and a path vertex, or one hub and a cycle edge. Hence the graph and all triangle rules have size $O_D(n)$. Each circuit operation uses a bounded number of tests for fixed $D$ and each test has $D+2$ generating rules. All trees and the outside construction have linear size. Auxiliary arcs go up the path tree, down its outside construction, and then forward through the equality names. From there the two possible branches pass through the tree for $B_0$ and $G$, or directly through an operation, before reaching the final tree. Stages may be skipped. Each tree has logarithmic height. This proves the asserted bounds on counts and depth. Encoding edges by their endpoints and names by indices costs $O_D(n\log(n+2))$ bits in all.
\end{proof}

\subsection{What changes if one may rewrite the rules?}\label{sec:redesign}

The previous proof singles out one input for which no auxiliary can be deleted from the given list. To measure the effect of allowing a different proof, we adapt the counting argument in \cite[Theorem 4.1]{LiHorn} and the use of chordal completion for transitivity in \cite{BV}.

\begin{proposition}[The cost of a different proof]\label{prop:redesign}
For the visible graph of Section~\ref{sec:graph}, the minimum number of auxiliary names among all conservative binary rule lists is $m-2$, where $m$ is the path length. This minimum is attained with linear definitions. Every conservative binary list for this graph has a directed path of at least $\lceil\log_2 m\rceil-2$ arcs among its auxiliaries.
\end{proposition}
\begin{proof}
From the $m$ path edges the only new visible consequence is $e_*$. No proper subset of these inputs implies it. Take a forward derivation up to the first occurrence of $e_*$. Keep the first producing rule of each derived name, then keep only ancestors of the target and the target itself. The resulting directed acyclic graph must use all $m$ inputs, since otherwise it would derive $e_*$ from a proper subset. Its $r$ derived vertices include exactly one visible vertex. Connectivity and the two-premise bound give
\[
                   m+r-1\ \le\ \#\mathrm{arcs}\ \le\ 2r .
\]
Consequently $r-1\ge m-2$ auxiliaries occur, even when subproofs are shared. Unfolding this derivation into a binary tree gives at least $m$ input leaves. Some root-to-leaf path has length at least $\lceil\log_2 m\rceil$, and removing the first and last arcs leaves a path entirely among auxiliaries.

For the upper bound add the $m-2$ diagonals $\{c_0,c_i\}$ for $2\le i\le m-1$ as auxiliary equalities. Keep the original triangle rules and add all three rules on each triangle of the fan at $c_0$. They are sound with linear meanings. Components containing a hub are handled as before. In a hub-free component a missing cycle edge can be implied only when every other cycle edge is present. If the missing edge is $e_*$, propagate equalities to $c_0$ forward along the path. If it is $e_i$, propagate from $c_0$ up to $c_{i-1}$ and from $c_m$ back to $c_i$ using $e_*$. This gives both endpoints equal to $c_0$ and hence $e_i$, directly if one endpoint is $c_0$. Thus all visible implications are recovered.
\end{proof}

The minimum counts names without an acyclicity requirement. If acyclicity among auxiliaries is desired, keep the triangles of the original graph, the path tree, its outside names and \eqref{eq:short}, and add $T\to e_*$. These linear definitions use $O(m)$ names with logarithmic depth. The lower bounds concern the given visible graph and binary rules. With unrestricted bodies one can instead list the simple paths implying each endpoint edge.

\subsection{A worked example over finite extensions of the two-element field}

\begin{example}\label{ex:tower}
For $Y:X^2+X+1=0$ one can use three operations and three wire tests.
\[
\begin{aligned}
          xy-zt&=0, &t(z+x-u)&=0, &t(u+a'-v)&=0,\\
            x&=y, &a'&=t, &v&=0 .
\end{aligned}
\]
Each operation uses distinct slots internally. Reusing a coordinate in different operations is harmless because each row generates its own head. For $t\ne0$ the three equations evaluate the polynomial at $x/t$ and the last test sets its value to zero. In characteristic two the roots are precisely the nonidentity cube roots of unity. Since $\F_{2^j}^{\,*}$ is cyclic, a root exists exactly when $3$ divides $2^j-1$, or equivalently when $j$ is even. Thus a single rule list has minimum degree $D$ at odd $j$ and $D+1$ at even $j$. This is compatible with extension preservation. Inside an algebraic closure, $\F_{2^j}\subseteq\F_{2^k}$ holds precisely when $j\mid k$. Every multiple of an even index is even. The visible implications are unchanged. Replacing $a'=t$ by $a'=0$ gives a control example with the solution $x=0$ at $t=1$ over every field.

\Needspace{13\baselineskip}
For a direct count take $K=\F_2$, $D=2$ and the path in the order
\[
           0,\ x,\ y,\ z,\ u,\ a',\ v,\ d_1,\ d_2,\ d_3,\ t .
\]
With three hubs the space has $2^{13}$ points. The table counts the points of $X_F$ with $t=1$ in the least interpretation of the auxiliary-headed rules at each degree bound.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Wire test & Degree $1$ & Degree $2$ & Degree $3$\\
\midrule
$a'=t$ & $64$ & $0$ & $0$\\
$a'=0$ & $64$ & $16$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, at degree one the equality names can be exact while $G$ and the operations are forced everywhere. Thus $x,z,u$ and the three hubs are free. At degree two the least operation sets are exact by the gate calculation, since all these choices simultaneously satisfy the auxiliary-headed rules. The first choice of wire test permits no root, and the second permits two, each fixing $z,u$ and leaving the three hubs free. At degree three the sound interpretation already constructed rules out every violation.
\end{example}

\section{Complexity and the fields of failure}\label{sec:consequences}

\begin{proof}[Proof of Theorem~\ref{thm:complexity}]
At fixed $D$, $H=\binom{d+D}{D}$ is polynomial in $d$, so Proposition~\ref{prop:short} reduces $\Bad_D(K)$ to $\Eq(K)$. For $D\ge2$ the reverse reduction is exactly \eqref{eq:jump}. Neither map needs to know the characteristic or the size of $K$.

For $\Eq(K)$ over a fixed finite field one may guess each variable value and evaluate the circuit in polynomial time. Conversely, Boolean satisfiability \cite{Cook} reduces to $\Eq(K)$ by constraining the inputs to bits, representing AND by multiplication and NOT by subtraction from one, and requiring the output to be one. Thus $\Eq(K)$ is $\NP$-complete. Complementing gives the classification of feasibility at $D\ge2$, and Proposition~\ref{prop:pc} supplies the degree-one row.

Over $\R$, circuit equations are existential real constraints, using one variable per gate. Conversely take an existential real formula with polynomial comparisons and push negations to the comparisons. After changing signs where needed, replace $f\ge0$ by $f=z^2$, $f>0$ by $fz^2=1$ and $f\ne0$ by $fz=1$, with fresh existential variables. These witnesses can be moved to the front through conjunctions and disjunctions because they are private to their atoms. Encode the remaining Boolean combinations by \eqref{eq:bit}. This is a polynomial reduction from the existential theory of the reals in its usual encoding \cite{SCM}. It proves the asserted $\ER$-completeness.
\end{proof}

There is also a logical interpretation in which the rules are held fixed while the field varies. By an existential sentence we mean a sentence in the language of rings with a block of existential quantifiers and a quantifier-free matrix, without field-specific parameters.

\begin{corollary}\label{cor:spectra}
Fix $D\ge2$. As $\cR$ varies over finite rule lists with integer visible forms, the classes
\[
                      \{K:\delta_K(\cR)>D\}
\]
are exactly the classes of fields defined by existential sentences. The same classes occur when one restricts to the rule lists produced by Theorem~\ref{thm:jump}. Restricted to finite fields, they are precisely the first-order definable classes preserved under finite field extensions.
\end{corollary}
\begin{proof}
The certificate in Proposition~\ref{prop:short} gives one direction. For the converse, ring terms give integer polynomials and \eqref{eq:bit} turns any quantifier-free matrix into simultaneous equations with extra existential variables. Apply Theorem~\ref{thm:jump} once to that system. The finite-field assertion now follows from the equivalence between extension preservation and existential definability on finite fields in \cite[Corollary 4.4]{LiImp}.
\end{proof}

Example~\ref{ex:tower} and Proposition~\ref{prop:redesign} isolate the role of the proof. The same visible implications have a linear presentation over every field, while a specified way of deriving them can detect the existence of a root in the field.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}